\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\DeclareMathOperator{\Sym}{Sym}

\title{Power-of-two cycles in Petersen covers and sparse graphs}
\author{MathLab\\\small Chengyi Fang, research sponsor}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every vertex of an abelian Petersen cover lies on a simple cycle of
length eight or sixteen. We characterize the adjacent commutation
patterns on the six rim voltages that force such a cycle somewhere,
and those that force one through every vertex above a specified root.
We also prove that minimum degree three and pathwidth at most three
force a four- or eight-cycle. Additional results concern the cubic
components of a minimal counterexample, binary suppression and
enumeration with at most two degree defects, and integer bounds for
missing nonbacktracking walk lengths.
\end{abstract}
\section{Introduction}
Erd\H{o}s and Gy\'arf\'as ask whether every finite simple graph of
minimum degree at least three has a simple cycle whose length is a
power of two \cite{problem}. Liu and Montgomery answered this for
sufficiently large minimum degree \cite{liu-montgomery}.
For minimum degree three, Carr's cubic-vertex
structure \cite{carr} was strengthened by Ducoffe and Dumitru
\cite{two-defect-suppression:dd}. Olsen's computational and
nonbacktracking programme supplies further baselines. The sections
below give results for particular graph classes or conditional
constraints on counterexamples. In particular the exclusions in the
Petersen-cover constructions apply to each prescribed finite length cap.
\tableofcontents

\section{Petersen covers and adjacent commutations}

Choose a vertex $o$ of the Petersen graph. Its breadth-first tree $T$ of
depth two has three branches $b_0,b_1,b_2$. Its six leaves form a cycle
$q_0q_1\cdots q_5q_0$, with $q_i$ joined to $b_{i\bmod3}$.
These edges, the three edges incident with $o$, and the six rim edges
describe the whole graph. Rim indices below are taken modulo 6.
One can use this presentation at any vertex by vertex transitivity.

In a graph cover, identify the fibre over each vertex with the fibre
$\Omega$ over $o$ by lifting the unique tree path. Each tree edge then
preserves the sheet. Write $x_i\in\Sym(\Omega)$ for the permutation
assigned to $q_iq_{i+1}$ in the forward direction, and use a right action
so that products are read in traversal order. The reverse edge acts by
$x_i^{-1}$. Changing the identification at $o$ conjugates all six
permutations together.

\begin{theorem}\label{petersen-covers:thm}
If $x_i x_{i+1}=x_{i+1}x_i$ for at least five of the six indices $i$,
then every vertex over $o$ lies on a simple 8- or 16-cycle.
\end{theorem}

\begin{lemma}\label{petersen-covers:theta}
Fix a sheet $t$. If $p=x_i$ and $r=x_{i+1}$ commute and both move $t$,
then either $tpr=t$ or there is a simple 16-cycle through $(o,t)$.
\end{lemma}
\begin{proof}
There are three internally disjoint paths from $o$ to $q_{i+1}$.
The tree path $A$ has length 2. The paths $B$ and $C$ go through
$q_i$ and $q_{i+2}$ respectively and have length 3. Their sheet maps
are $1,p,r^{-1}$. The abelian group $\langle p,r\rangle$ acts on the
orbit of $t$ as translations of its quotient by the stabilizer of $t$.
Use additive coordinates on that quotient with $t=0$. If $tpr\ne t$,
the three translations $0,u,v$ for $A,B,C$ are pairwise distinct.

Lift $AB^{-1}CA^{-1}BC^{-1}$ from $(o,t)$. The three visits to $o$
before the return have coordinates $0,-u,v-u$, and the three visits to
$q_{i+1}$ have coordinates $0,v-u,v$. Each list has distinct entries,
and the walk returns to its starting sheet. Different base paths have
disjoint interiors. The two lifts of the same path start, when oriented
from $o$, at different sheets, so their interiors are disjoint as well.
The length is $2(2+3+3)=16$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{petersen-covers:thm}]
Fix $t\in\Omega$, and suppose that $(o,t)$ lies on neither an 8-cycle
nor a 16-cycle. Call an index fixed if $tx_i=t$. By Lemma~\ref{petersen-covers:theta},
the ordered product of two consecutive nonfixed permutations fixes $t$
whenever that pair commutes.

Two observations give 8-cycles. First, any four consecutive rim edges
whose product fixes $t$ give such a cycle through $(o,t)$. Their
endpoints are on different branches, so the four rim edges and the
four-edge tree path between their endpoints form a simple base cycle.
Second, two fixed indices cannot differ by 2. Indeed, the rim edge
$q_iq_{i+1}$ and its tree return form a pentagon through $o$. For the
edges at $i$ and $i+2$, these pentagons intersect exactly in the edge
$ob_{i\bmod3}$ and its endpoints. If both indices are fixed, the lifted
pentagons through $(o,t)$ intersect in that same lifted edge and its
endpoints. Their complementary four-edge paths give a simple 8-cycle
through $(o,t)$.

Each parity class of the six indices contains at most one fixed index,
since any two indices of the same parity differ by $2$ or $-2$. This
leaves three cases.
\begin{enumerate}
\item With at most one fixed index, rotate the labels so $1,2,3,4,5$
are nonfixed. The block $1,2,3,4$ uses the pairs $(1,2),(3,4)$.
The block $2,3,4,5$ uses $(2,3),(4,5)$. At most one of the four
distinct pairs fails to commute. In at least one block both ordered
pair products fix $t$.
\item With adjacent fixed indices, take them to be $0,1$. The blocks
$0,1,2,3$ and $4,5,0,1$ need only $(2,3)$ and $(4,5)$ to commute,
respectively. At least one does.
\item With opposite fixed indices, take them to be $0,3$. The blocks
$0,1,2,3$ and $3,4,5,0$ need only $(1,2)$ and $(4,5)$ to commute,
respectively. Again at least one does.
\end{enumerate}
In each case a four-edge block fixes $t$, which gives the required
contradiction.
\end{proof}

\begin{corollary}
Every vertex of a regular abelian cover of the Petersen graph lies on
a simple 8- or 16-cycle. The same conclusion holds above any base
subgraph isomorphic to the Petersen graph when the restricted cover
has abelian monodromy.
\end{corollary}
\begin{proof}
Choose the projection of the specified vertex as $o$. In the abelian
cover all six permutations commute. Restricting a cover to a subgraph
gives a cover of that subgraph, with the lifted cycles still simple in
the ambient graph.
\end{proof}

\begin{theorem}\label{petersen-covers:three}
An arbitrary Petersen cover contains a simple 8- or 16-cycle if the
pairs $(x_0,x_1)$, $(x_2,x_3)$ and $(x_4,x_5)$ commute.
\end{theorem}
\begin{proof}
Use the fixed indices for a sheet $t$ as above, now assuming there is
no 8- or 16-cycle anywhere. Any two nonfixed permutations in one of
the three listed pairs have ordered product fixing $t$. As in
Theorem~\ref{petersen-covers:thm}, there is at most one fixed index of each parity.
If at most one index is fixed, at least two of the three listed pairs
are wholly nonfixed. They form a four-edge block in one of the two
cyclic orders. If opposite indices are fixed, the two intervening
pairs of nonfixed indices start at positions of opposite parity. One
pair is listed, so the four-edge arc consisting of the two fixed edges
and that intervening pair fixes $t$.

If two adjacent indices are fixed and form a listed pair, the other two
listed pairs give a four-edge block. Otherwise, rotate by an even
number of steps so that $x_1,x_2$ fix $t$. Both $x_4,x_5$ move $t$,
so $x_4x_5$ fixes $t$. The rim paths $q_1q_2q_3$ and $q_4q_5q_0$
start and finish on sheet $t$. Join $q_1$ to $q_4$ via their common
parent and $q_3$ to $q_0$ via theirs. The two parents are different,
and these four paths form a simple 8-cycle on lifting. This last
cycle avoids the chosen root.
\end{proof}

\begin{theorem}\label{petersen-covers:four}
For any $M\ge16$ there is a finite connected regular Petersen cover
having exactly four commuting adjacent rim pairs and no power-of-two
cycle of length at most $M$.
\end{theorem}
\begin{proof}
Take a finite group generated by $a,b,c,d$ with no nontrivial freely
reduced relation of length at most $M$. To see existence directly,
take the ball of radius $M$ in the reduced words on four letters.
For each positive generator extend its partial right multiplication
map within that ball to a permutation of the ball. When read from
the empty word, any reduced word of length at most $M$ follows its
successive prefixes, so every nonempty such word acts nontrivially.
The four permutations generate the required finite group.

In its regular action assign the six voltages in cyclic order
$(1,a,b,1,c,d)$. The pairs $(a,b)$ and $(c,d)$ fail to commute by
the choice of group. Every sheet contains a copy of $T$ plus the two
identity rim edges. Its only cycles are two pentagons and a hexagon:
the two pentagons share exactly the path $b_0ob_1$, and all other
edges off their union form trees. Contract each such copy to a vertex.
The result is the Cayley graph on $a,b,c,d$, with each edge
corresponding to exactly one edge between original copies. This Cayley
graph is simple and has girth greater than $M$, by the reduced-word
condition. A simple cycle using any inter-copy edge projects to a
nonempty closed trail in the contracted graph, since it cannot use the
same inter-copy edge twice. Such a trail contains a simple cycle and
therefore has length greater than $M$. The original cover is connected
since the voltages generate the group.
\end{proof}

\begin{theorem}\label{petersen-covers:classify}
Let $S\subseteq\mathbb Z/6$ prescribe the relations
$[x_i,x_{i+1}]=1$ for $i\in S$. Every finite Petersen cover satisfying
these relations has an 8- or 16-cycle if and only if $S$ contains all
three even indices or all three odd indices. In every other case and for
each $M\ge16$, some finite connected regular cover satisfying $S$
avoids every power-of-two cycle of length at most $M$.
\end{theorem}
\begin{proof}
Theorem~\ref{petersen-covers:three} and rotation give sufficiency. Otherwise there are
two omitted indices of opposite parity. They are opposite or adjacent
on the rim. For opposite omissions, rotate the construction of
Theorem~\ref{petersen-covers:four}. For adjacent omissions, rotate the indices so the
omissions are 1 and 2. In the free group $F(a,b,c)$ assign
\[
        (x_0,x_1,x_2,x_3,x_4,x_5)=(1,a,b,c,c^{-1},c).
\]
The infinite regular cover has the prescribed commutations. Its sheets
split along the right-$c$ lines $\{g c^s:s\in\mathbb Z\}$.
The edges for $a,b$ are bridges: each is the only edge above its
corresponding $a$- or $b$-edge in the Cayley tree of $F(a,b,c)$
under the map which contracts each sheet to a point and identifies
the three $c$ connections between consecutive sheets. Thus a cycle
lies entirely over one $c$-line.

Each sheet of this line contains $K=T+q_0q_1$, whose only cycle is a
pentagon. Write $j_s$ for $q_j$ in sheet $s$. Each interface from $s$
to $s+1$ has precisely the three edges
\[
       3_s4_{s+1},\qquad 5_s4_{s+1},\qquad 5_s0_{s+1}.
\]
A simple cycle that crosses an interface uses exactly two of its
edges, by parity across the cut. For distinct endpoints in its
leftmost sheet, the two possible $q_3$--$q_5$ paths in $K$ have
lengths 4 and 7. For distinct endpoints in its rightmost sheet, the two
possible $q_4$--$q_0$ paths have lengths 3 and 4. Coincident endpoints
give a path of length zero. A cycle crossing exactly one interface
therefore has length in $\{5,6,9,10,12,13\}$: choosing the first two
edges makes the right path trivial, choosing the last two makes the
left path trivial, and choosing the first and third requires two
nontrivial paths.

For $k\ge2$ interfaces, each intermediate sheet must contain two
vertex-disjoint paths joining $\{q_4,q_0\}$ to $\{q_3,q_5\}$.
Indeed, if the two crossing edges share an endpoint on the interior
side of a cut, the cycle closes without reaching the next sheet.
Pairing two left ports together inside an intermediate sheet also
closes the cycle on that side. To see uniqueness of the through
pairing, the path ending at $q_5$ must use $o$ and $b_2$, and the
other path must end via $b_0$ at $q_3$. In $K-o$ every path from
$q_4$ to $b_0$ uses $q_0$. Since $q_0$ is the other left port,
$q_0$ must be paired with $q_3$. Their path is $q_0 b_0 q_3$.
The other path is then $q_4 b_1 o b_2 q_5$. Their lengths sum to 6.
Consequently the length of the whole cycle is
\[
     2k+6(k-1)+u+v,\qquad
     u\in\{0,4,7\},\quad v\in\{0,3,4\}.
\]
No such $u+v$ is $6$ modulo 8. No cycle in the infinite cover has
length divisible by 8, and there is no 4-cycle.

For the finite construction replace $F(a,b,c)$ by the finite group
of permutations on its radius-$M$ ball constructed as in
Theorem~\ref{petersen-covers:four}. A simple cycle of length at most $M$ in the
quotient cover has a voltage word of length at most $M$ that represents
the identity in this group. Its freely reduced word must be empty,
so its lift to the infinite cover closes after one traversal. That
lift is simple since its projection is simple. This rules out the
claimed lengths in the finite cover.
\end{proof}

\begin{theorem}\label{petersen-covers:pointwise}
The prescribed set $S$ forces an 8- or 16-cycle through each vertex
over the specified root in every cover if and only if $|S|\ge5$.
For each $|S|\le4$ and each $M\ge16$, there is a finite connected
regular cover satisfying $S$ in which no vertex over the root is
on a power-of-two cycle of length at most $M$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{petersen-covers:thm} for sufficiency. If the complement of $S$
contains indices of opposite parities, Theorem~\ref{petersen-covers:classify} gives
necessity. Otherwise rotate the indices so that 3 and 5 are omitted.
Assign $(a,1,1,b,c,c^{-1})$ in $F(a,b,c)$. Only the adjacent pairs
at 3 and 5 fail to commute. As before, the $a$- and $b$-edges are
bridges, so consider one $c$-line. Within a sheet the graph is
$K'=T+q_1q_2+q_2q_3$. Its only cycles are the two pentagons and
the hexagon of a $(2,3,3)$-theta. The two edges at the interface
from $s$ to $s+1$ form the path $4_s5_{s+1}0_s$. A simple cycle
cannot span two interfaces: at its first interface it enters the
upper side and must return via the same vertex $5_{s+1}$, leaving
no room for a path farther on. Thus each crossing cycle is this
two-edge path plus a $q_0$--$q_4$ path in $K'$.

The latter path starts via $b_0$ and ends via $b_1$. Removing these
two terminal edges leaves a $b_0$--$b_1$ path of length 2, 4, 5, or
5. They are respectively $b_0 o b_1$, $b_0 q_3 q_2 q_1 b_1$,
$b_0 o b_2 q_2 q_1 b_1$, and $b_0 q_3 q_2 b_2 o b_1$.
The four possible crossing cycles thus have lengths 6, 8, 9, and 9.
Only the 8-cycle is a power-of-two cycle, and its path avoids $o$.
The finite quotients constructed in Theorem~\ref{petersen-covers:classify} preserve
this property through any fixed length $M$ by lifting any hypothetical
short simple cycle through a root vertex to the free-group cover.
\end{proof}

\paragraph{Sharpness and nonabelian examples.}
Exoo proved that an abelian lift of an $m$-edge theta has girth at most
$2m$. He constructed a 960-vertex Petersen lift with voltage group
$\mathbb Z_{48}\times\mathbb Z_2$ and girth 16
\cite[Section~2, Observation~2 and Figure~1]{petersen-covers:exoo}. This example
attains the bound in Theorem~\ref{petersen-covers:thm}. The theta girth bound alone
allows cycles of other lengths when the doubled walk has collisions.
The doubled theta walk also appears in
\cite[Definition~4.2 and Proposition~4.4]{petersen-covers:kelley}. With vertex-simple
cycles, its exact length need not survive in each lift: the identity
cover of the $(2,3,3)$-theta has only 5- and 6-cycles. The sheet
distinctions in Lemma~\ref{petersen-covers:theta} are what guarantee simplicity here.

For each $n\ge3$, augment the six tree-normalized voltages of this lift
with a second coordinate in $S_n$. Put $(1\ 2)$ and $(1\ 2\ \cdots\ n)$
on two nonadjacent rim edges and put the identity on the others.
Let $H$ be the subgroup of the direct product generated by these six
pairs. Its projection onto $S_n$ is surjective, so the corresponding
connected regular $H$-cover has at least $10n!$ vertices and nonabelian
deck group. All adjacent pairs commute at the chosen root. Projection
to Exoo's lift is a cover, and a simple cycle projects to a cyclically
nonbacktracking walk containing a cycle of no greater length. Hence the
new cover has girth at least 16, and Theorem~\ref{petersen-covers:thm} gives girth 16.

\paragraph{Further lifts.}
If a graph contains a simple cycle of length $L$, its inverse image in
a regular cover with finite $2$-group of deck transformations is a union
of simple cycles of length $L\,2^s$. Indeed, the return map on a fibre
acts by a group element of order $2^s$. In particular, every further
tower of regular finite $2$-group covers, including iterated double
covers, preserves the pointwise power-of-two conclusion. Applied to the
abelian Petersen cover, the lifted lengths have the form $8\cdot2^s$ or
$16\cdot2^s$, where the exponent may grow at each stage.

\section{Pathwidth three forces a four- or eight-cycle}

\begin{theorem}
Every nonempty finite simple graph of minimum degree at least three and
pathwidth at most three contains a simple cycle of length four or eight.
\end{theorem}

\begin{proof}
Suppose there is a counterexample. By taking disjoint copies we can
assume there are at least twelve vertices. Concatenating decompositions
preserves the width. Use a smooth path decomposition of width three.
Each bag has size four and each step forgets exactly one vertex and
introduces a fresh vertex. Such a decomposition exists for every graph
of pathwidth at most three on at least four vertices (see
\cite[Section 2]{pathwidth-three:bachtler}). After each forgetting step the three
remaining vertices form the boundary. The forgotten vertex has all its
neighbors among earlier forgotten vertices and the other three in its bag.
Record edges incident to vertices as they are forgotten. This convention
leaves edges within the boundary undecided.

The first forgotten vertex $u$ is adjacent to all three other vertices
$a,b,c$. The next fresh vertex $x$ cannot itself be forgotten immediately.
It would have to join $a,b,c$, making a four-cycle with $u$. Thus up to
symmetry $a$ goes next. It needs two further neighbors among $b,c,x$,
and cannot join both $b,c$ since $a,b,u,c,a$ would be a four-cycle.
Relabel so that it joins $b,x$. In the resulting boundary $b,c,x$, all
three pairs are already connected by a three-edge path:
\[
 b,a,u,c\qquad b,u,a,x\qquad c,u,a,x .
\]
No two boundary vertices can therefore be adjacent. A fresh vertex cannot
be the next forgotten one since joining both $b,c$ makes a four-cycle
through $u$. Neither $c$ nor $x$ can be forgotten with degree three,
since each has only one recorded edge and can gain only the edge to the
fresh vertex. Consequently $b$ is forgotten and joins the fresh vertex.

There is now a triangle $t_1t_2t_3$ with one boundary leaf $p_i$ at
each $t_i$. A boundary edge would close a three-edge path. The only
recorded edge at each leaf is its edge to the triangle, so it has
insufficient degree to be forgotten. The next step forgets the
fresh vertex $z$ and joins it to
$p_1,p_2,p_3$. Call the resulting seven-vertex graph $H$. For any
distinct $i,j$ and the remaining index $k$, there are simple paths
between $p_i,p_j$ of lengths $2,3,4,5$:
\[
\begin{array}{c|l}
2&p_i,z,p_j\\
3&p_i,t_i,t_j,p_j\\
4&p_i,t_i,t_k,t_j,p_j\\
5&p_i,z,p_k,t_k,t_j,p_j .
\end{array}
\]

Suppose the current boundary consists of one terminal for each $i$,
either $p_i$ itself or a new leaf $p'_i$ joined to $p_i$. Say the latter
arm is extended. No two terminals can be adjacent. Two unextended
terminals have a path of length three, a mixed pair has a path of length
$1+2=3$, and two extended terminals have a path of length $1+5+1=7$.
The paths just listed are simple even if the remaining arm is extended.
Also, the fresh vertex cannot be forgotten immediately. Two of the
three terminals have the same extension status. If they are unextended
they share a path of length two. If extended they share a path of
length $1+4+1=6$. Joining the fresh vertex to the pair thus closes a
four- or eight-cycle.

It follows that a forgotten terminal can gain only one edge, to the
fresh vertex. An extended terminal has just one recorded edge, so it
cannot be forgotten. Each unextended terminal has exactly two recorded
edges, and forgetting it extends its arm once. After three extensions
no step is possible. The decomposition of a graph on at least twelve
vertices has at least eight forgetting steps before its last bag. The
eighth is impossible (three initial steps, the step at $z$, and at most
three extensions). This is the contradiction.
\end{proof}

In particular every counterexample to the Erd\H{o}s--Gy\'arf\'as
conjecture has pathwidth at least four. The path decomposition is
essential in this argument: at a branching bag of a tree decomposition,
another entire subgraph can attach to its boundary.

\section{Cubic components of a minimal counterexample}

Let $G$ be a finite simple graph of minimum degree at least three, without a
cycle of power-of-two length. Suppose $G$ is minimal under taking proper
subgraphs with these properties. A counterexample minimizing order and then
size in any subgraph-closed class has this minimality. Write $L$ for its
degree-three vertices, $H$ for the remaining vertices, and
$\ell=|L|$, $h=|H|$, $n=\ell+h$. For $h=0$, every vertex is cubic, so all
the lower bounds on $\ell/n$ below hold directly. We assume $h>0$ henceforth.

Ducoffe and Dumitru prove $\ell\ge 2n/3+1$ for a minimum-order, minimum-size
counterexample in the unrestricted class
(\href{https://arxiv.org/abs/2609.28594}{arXiv:2609.28594}, Theorem 3.7).
Bisch identifies the common degree-four neighbour of an isolated edge of
$G[L]$ (\href{https://ajbisch.github.io/papers/erdos-gyarfas.html}{July 2026}).
The following component count gives a girth-dependent bound and quantifies
the structure near cubic density $2/3$.

\begin{theorem}
Let $g$ be the girth of $G$. Every component $C$ of $G[L]$ has at least
$g-1$ vertices. Moreover, if $c$ is the number of these components,
$b=|E(G[L])|-\ell+c$ is their total cycle rank, and
$e=\sum_{x\in H}(\deg_G(x)-4)$, then
\begin{align}
 2(\ell-2h)&=\sum_C (|V(C)|-2)+2b+e, \label{degree-structure:eq:identity}\\
 \frac{\ell}{n}&\ge\frac{4(g-1)}{5g-3}. \label{degree-structure:eq:girth}
\end{align}
In particular, a triangle-free example has at least $8n/11$ cubic vertices,
and a bipartite example has at least $20n/27$ cubic vertices.
\end{theorem}

\begin{proof}
$H$ is independent, since an edge of $G[H]$ could be deleted while preserving
minimum degree three. For any component $C$ of $G[L]$, the nonempty graph
$G-V(C)$ is a proper subgraph. Thus some vertex $x$ outside $C$ has degree
at most two in it. Such $x$ belongs to $H$, since the degrees of all the
remaining cubic vertices are unchanged. It follows that $x$ has at least
$\deg_G(x)-2\ge2$ neighbours in $C$. Two of them, a simple path between
them in $C$, and $x$ form a cycle of length at most $|V(C)|+1$. This proves
the component size bound. If $|V(C)|=g-1$, the shortest path in $C$
between the two chosen neighbours has length exactly $g-2$ and visits every
vertex of $C$. Any chord would shorten it, so $C$ is an induced path and
$x$ sees its two ends. Counting the edges between $L$ and $H$ gives
\[
 4h+e=3\ell-2|E(G[L])|=\ell+2c-2b.
\]
Rearranging gives \eqref{degree-structure:eq:identity}. Since $c\le\ell/(g-1)$ and
$b,e\ge0$, it follows that $4h\le (1+2/(g-1))\ell$, proving
\eqref{degree-structure:eq:girth}. A counterexample has no $4$-cycle, so triangle-free
implies $g\ge5$ and bipartite implies $g\ge6$.
\end{proof}

\begin{corollary}
Put $d=\ell-2h$ and let $p$ be the number of two-vertex components of $G[L]$.
They extend to $p$ pairwise vertex-disjoint triangles, each on two cubic
vertices and a vertex of degree four. Their number satisfies
\[
 p\ \ge\ h-\tfrac52 d+3b+\tfrac32e.
\]
In particular, at most $17d/2$ vertices of $G$ lie outside these triangles.
\end{corollary}

\begin{proof}
For a two-vertex component $uv$, the witness $x$ from the preceding proof
sees both vertices and has degree four. Uniqueness follows because two
common neighbours would form a $4$-cycle with $u,v$.
If $x$ served two components, its four neighbours would be their four
vertices. Each of them has one additional neighbour in $H$ besides $x$.
The four additional neighbours are distinct, since a repeated endpoint
would have two common neighbours with $x$ and hence give a $4$-cycle.
Removing $x$ and the two components leaves
these four vertices with degree at least three, and changes no other
surviving degree. This contradicts minimality. Thus the triangles are
vertex-disjoint.

For each integer $s\ge3$ one has $s\le3(s-2)$. It follows from
\eqref{degree-structure:eq:identity} that
\[
 \ell-2p=\sum_{|V(C)|\ge3}|V(C)|
 \le 3(2d-2b-e).
\]
Substitute $\ell=2h+d$ and rearrange. Finally,
$n-3p=3h+d-3p\le17d/2$.
\end{proof}

\begin{corollary}
If $\nu$ is the maximum number of vertex-disjoint triangles of $G$, then
\[
 11\ell\ \ge\ 8n-3\nu+2e+4b.
\]
\end{corollary}
\begin{proof}
Let $q$ count components of $G[L]$ on three vertices. Such a component
cannot be a triangle, since a high vertex adjacent to two of its vertices
would form a $4$-cycle with them and the third. Thus it is a path of length
two. A witness $x$ whose degree falls below three when this component is
deleted must see two adjacent vertices on the path, since seeing both ends
would give a $4$-cycle. This $x$ has degree four and is unique because the
middle vertex of the path has just one high neighbour.

Each two- or three-vertex component thereby gives a triangle with a
designated high vertex. No high vertex serves more than two such
components, since it has degree four and sends two edges into each.
By the preceding corollary it serves at most one two-vertex component.
Give weight two to each two-vertex component and one to each three-vertex
component. Each distinct high vertex used has weight at most three.
Choosing one of its triangles for each such high vertex gives a
vertex-disjoint packing. Therefore $2p+q\le3\nu$. Counting components by
size gives $4c\le\ell+2p+q$. Substitution in
$8h+2e=2\ell+4c-4b$ gives the result.
\end{proof}

The next argument uses addition of path-length intervals under vertex
replacement. A general treatment for three-terminal replacements is given
in \href{https://arxiv.org/abs/2609.04686}{arXiv:2609.04686}.

\begin{theorem}
Contract the $p$ triangles of the corollary to obtain a graph $Q$.
Call their contracted vertices marked. For a cycle $C$ of length $r$ in
$Q$, let $t(C)$ count the marked vertices at which the two cycle edges were
attached to distinct vertices of the original triangle. The simple cycles
of $G$ projecting onto $C$ realize exactly the integer interval
\[
 [r+t(C),\ r+2t(C)].
\]
Orient every edge between marked vertices from the triangle where it meets
a cubic vertex towards the triangle where it meets the degree-four vertex.
If every vertex of $C$ is marked and $s$ is the number of sinks on this
oriented cycle, then its interval is
\[
 [2r-s,\ 3r-2s].
\]
In particular it contains $2r$. If the cycle is consistently directed,
its interval is $[2r,3r]$.
\end{theorem}

\begin{proof}
Write $x_i$ for the degree-four vertex of marked triangle $i$. Both cubic
vertices of the triangle have a single exterior neighbour, always in $H$.
Each exterior neighbour of $x_i$ is cubic. Thus an edge between two
triangles has the asserted orientation. Two edges between $i$ and $j$, in
either combination of directions, would give two distinct common neighbours
of $x_i$ and $x_j$, a $4$-cycle. Similarly, an uncontracted vertex in $H$
has at most one neighbour in triangle $i$ by the same $4$-cycle exclusion,
and an uncontracted cubic vertex can attach only to $x_i$. Consequently
$Q$ is simple and contraction preserves minimum degree at least three.

Inside each contracted triangle, if the two cycle edges attach at the
same vertex, simplicity forces the lift to pass directly through that
vertex. If they attach at distinct vertices, one may connect them by a
path of length one or two inside the triangle. These choices are
independent, as the triangles are vertex-disjoint and $C$ visits each
contracted vertex just once. The $r$ exterior edges and the internal path
lengths give the claimed exact interval.

At a sink the two incoming edges both attach to $x_i$. At a source they
attach to the two different cubic vertices. At a vertex with one incoming
and one outgoing edge they attach to $x_i$ and a cubic vertex.
Thus $t(C)=r-s$ on a wholly marked cycle. The sum of the indegrees along
it is $r$, so its number of sources is also $s$, whence $2s\le r$ and
$2r$ lies in the displayed interval.
\end{proof}

If $G$ is minimal first in order and then in size among \emph{all}
counterexamples and $p>0$, then $Q$ is smaller with minimum degree at
least three. It must contain a power-of-two cycle. For every such cycle
$C$ of length $r$, the lifting formula and avoidance of $r$ and $2r$ in
$G$ give $1\le t(C)<r/2$. In particular, $C$ must meet an unmarked vertex.
This last use of minimality requires that the contracted graph be in
the comparison class, and does not follow from subgraph-minimality alone.

These conclusions concern the structure of hypothetical minimal
counterexamples. Formula \eqref{degree-structure:eq:girth} at $g=3$ has leading constant
$2/3$. A fixed improvement to this unrestricted constant would require
additional information ruling out concentrations of the disjoint triangles
above.

\section{Pathwidth near the cubic density threshold}

\begin{theorem}
Let $G$ minimize the number of vertices and then edges among all
counterexamples to the Erd\H{o}s--Gy\'arf\'as conjecture. Let $\ell$ be
the number of vertices of degree three and let $h$ count the remaining
vertices. Then
\[
                  \operatorname{pw}(G)\le 4(\ell-2h)+3.
\]
\end{theorem}
\begin{proof}
The case $h=0$ follows from $\operatorname{pw}(G)\le |V(G)|-1$. Let
$H$ consist of the $h>0$ high-degree vertices. They form an independent
set, by edge minimality. A cubic vertex with three high neighbours could
be deleted without reducing any surviving degree below three. Thus the
cubic vertices split into $L_0,L_1,L_2$ according to their number of
neighbours in $H$. Write $a_i=|L_i|$ and
$e=\sum_{v\in H}(d_G(v)-4)$. Counting the edges across the partition gives
\[
           4h+e=a_1+2a_2,\qquad 2(\ell-2h)=2a_0+a_1+e.
\]

Use the auxiliary graph $M$ on $H$ of Ducoffe and Dumitru
(\href{https://arxiv.org/html/2609.28594v1}{Lemma 3.5}). Each vertex
of $L_2$ supplies one edge between its two high neighbours. This is a
simple graph, since parallel edges would give a four-cycle in $G$. Its
edges are realised in $G$ by internally disjoint paths of length two,
so a power-of-two cycle in $M$ would give one in $G$. A subgraph of $M$
of minimum degree three would thus be a smaller counterexample, which
is impossible. Order its vertices $v_1,\ldots,v_h$ by successively
removing a vertex with at most two remaining neighbours.

Let $B_i$ be the number of edges between the first $i$ vertices and the
rest of $M$. If $v_i$ has $s_i$ later neighbours, then
\[
 B_i-B_{i-1}=2s_i-d_M(v_i)\le4-d_M(v_i).
\]
Since $d_G(v)\ge4$, summing positive increments gives
\[
 \max_i B_i\le\sum_{v\in H}(4-d_M(v))_+
        \le\sum_{v\in H}(d_G(v)-d_M(v))=a_1 .
\]

Each $u\in L_2$ has exactly one cubic neighbour. If that neighbour
$w$ also belongs to $L_2$, the component $uw$ must have a common
degree-four neighbour $c\in H$: otherwise deleting $u,w$ would leave
minimum degree at least three. Two common neighbours would make a
four-cycle. The same $c$ cannot serve two such pairs. If it did, the
four cubic neighbours of $c$ would have four distinct additional high
neighbours (a repetition would give a four-cycle with $c$). Deleting
$c$ and the four cubic vertices would leave those additional neighbours
with degree at least three and give a smaller counterexample.

Replace each such centre $c$ in $M$ by the triangle $c,u,w$. Move the
$c$-ends of the two edges represented by $u,w$ to $u,w$, respectively.
All other edges keep their endpoints there. Call the resulting graph $K$.
The blocks replacing different vertices are disjoint. Order the blocks
in the order $v_1,\ldots,v_h$, and each block internally in any order.
At a cut between blocks at most $a_1$ vertices in the prefix have
neighbours in the suffix, since each such vertex has a distinct crossing
edge of $M$. At a cut inside a block, previous blocks can contribute no
more vertices than they did at the start of this block, and at most two
vertices of the current block have entered. Thus the largest such
boundary has size at most $a_1+2$. This bounds pathwidth: use bags
consisting of the preceding prefix boundary and the next vertex.

To obtain $G-(L_0\cup L_1)$ from $K$, subdivide once every edge represented
by an unpaired $L_2$ vertex. Indeed the latter vertex's sole cubic neighbour
was deleted. Subdividing these edges increases pathwidth by at most one:
at a bag containing the ends of an edge insert a copy with its subdivision
vertex added, using a separate copy for each edge. Finally include
$L_0\cup L_1$ in every bag. This proves
\[
 \operatorname{pw}(G)\le a_0+2a_1+3
       =4(\ell-2h)+3-3a_0-2e .
\]
\end{proof}
The use of minimality here includes comparison with subgraphs of $M$,
which need not be subgraphs of $G$ or members of a restricted graph class.

The same order describes the departures from degree four in $M$.
Set $d=\ell-2h$. Summing the numbers of later neighbours gives
\[
 \sum_{i=1}^h(2-s_i)=2h-|E(M)|=\frac{a_1-e}{2}\le d .
\]
Thus at most $d$ vertices have fewer than two later neighbours.
Moreover
\[
 \sum_{v\in H}|d_M(v)-4|
 \le \sum_{v\in H}(d_G(v)-d_M(v))+
     \sum_{v\in H}(d_G(v)-4)
 =a_1+e\le 2d.
\]
When edges point from earlier to later vertices, all but at most
$3d$ vertices have two incoming and two outgoing edges. Every
prefix cut meets at most $a_1$ edges. Both statements concern $M$
with all its vertices present.

\section{Binary suppression with two degree defects}

A graph is \emph{power-free} if it contains no simple cycle of length
$2^k$ for any $k\ge2$. All graphs are nonempty, finite and simple. A
subcubic graph of minimum degree two has at most $j$ defects if at most
$j$ of its vertices have degree two. Let $d_j$ be the least order of a
power-free graph with at most $j$ defects, or $+\infty$ if there is no
such graph. In particular $d_0$ is the least order of a cubic
counterexample.

\begin{lemma}\label{two-defect-suppression:lem:suppression}
Let $G$ be a power-free cubic graph, let $A$ be an independent set, and
write $B=V(G)\setminus A$. Let $M\in\mathbb F_2^{B\times A}$ record the
edges between $A$ and $B$. If $x\ne0$ and $Mx$ has weight $j\le2$, there
is a power-free graph with at most $j$ defects on at most $|x|$ vertices.
If $j=1$, it has exactly one defect and order $|x|$.
\end{lemma}

\begin{proof}
Put $S=\operatorname{supp}(x)$. Each row of $M$ has at most three
entries equal to one. The number of neighbours in $S$ is zero or two
at each even row. At each odd row discard one incidence with $S$.
Suppress every row with two remaining neighbours in $S$, and ignore
the others. The new graph has vertex set $S$. Its edges lift to
two-edge paths with distinct internal vertices. Parallel edges would
give a four-cycle in $G$. Thus each cycle lifts to a simple cycle of
twice the length, and the new simple graph is power-free.

Each vertex of $S$ starts with three incidences with $B$, because $A$
is independent. Each discarded incidence reduces its degree by one.
If both losses are at a single vertex, delete that vertex of degree one.
Its neighbour then has degree two and all other vertices are cubic.
In every other case the claimed bounds follow directly.
\end{proof}

\begin{theorem}\label{two-defect-suppression:thm:bipartite}
Suppose there is a power-free cubic bipartite graph with $m$ vertices
in each part. If its biadjacency matrix $M$ is singular over
$\mathbb F_2$, then $m\ge 3d_0/2$. If $M$ is invertible, then
\[
 d_1\le\left\lfloor\frac{2m+1}{3}\right\rfloor,
 \qquad
 d_2\le 2\left\lfloor\frac{m^2}{4(m-1)}\right\rfloor.
\]
In the invertible case, if $D$ is an integer lower bound for $d_1$
or for $d_2+1$ with $m/2\le D\le m$, then
\begin{equation}\label{two-defect-suppression:eq:plotkin}
 d_2\le 2\left\lfloor\frac{D(m-D)}{m-1}\right\rfloor.
\end{equation}
\end{theorem}

\begin{proof}
If $M$ is singular, apply Lemma~\ref{two-defect-suppression:lem:suppression} to a nonzero
kernel vector $x$. Every row contributes at most two incidences with
its support, so the resulting cubic graph has $d_0\le |x|\le 2m/3$.

Now suppose $M$ is invertible. Write $x_i=M^{-1}e_i$ for its inverse
columns. Each has odd weight, since all columns of $M$ have odd
weight. At most one row contributes three incidences with $\operatorname{supp}(x_i)$,
and the other rows contribute at most two. Thus Lemma~\ref{two-defect-suppression:lem:suppression}
gives $d_1\le |x_i|\le (2m+1)/3$. Applying the same step to $M^T$
shows that every row of $M^{-1}$ also has weight at least $d_1$.

For each $i$ choose $a\in\operatorname{supp}(x_i)\cap N(i)$, which
exists by the odd syndrome at $i$. If $j,k$ are the two other
neighbours of $a$, then $M(x_i+e_a)=e_j+e_k$. This gives a graph with
at most two defects on at most $|x_i|-1$ vertices. In particular
$|x_i|\ge d_2+1$, and applying the same argument to $M^T$ gives that
lower bound for the inverse row weights as well.

For distinct $i,j$, the vector $x_i+x_j$ is nonzero and its image is
$e_i+e_j$. It has even weight. If the row weights of $M^{-1}$ are $w_a$,
the mean Hamming distance between unordered pairs of columns is
\[
 \frac{1}{\binom{m}{2}}\sum_{a\in A}w_a(m-w_a).
\]
Each summand is at most $m^2/4$, and at most $D(m-D)$ if
$w_a\ge D\ge m/2$. Some distance is at most this mean, rounded down
to an even integer. Apply Lemma~\ref{two-defect-suppression:lem:suppression} to its pair.
\end{proof}

\begin{corollary}\label{two-defect-suppression:cor:bipartite-four}
If $d_2\ge t$, every power-free cubic bipartite graph with invertible
binary biadjacency matrix has at least $4t$ vertices.
\end{corollary}

\begin{proof}
Suppose $m\le 2t-1$. All inverse columns and rows have weight at least
$t+1$, as in Theorem~\ref{two-defect-suppression:thm:bipartite}. This requires $t+1\le m$.
Substituting $D=t+1$ in the unrounded pair bound gives
\[
 d_2 \le \frac{2(t+1)(m-t-1)}{m-1} < t,
\]
where the strict inequality is equivalent to
$m<2t-1+4/(t+2)$. This contradicts the hypothesis.
\end{proof}

\begin{theorem}\label{two-defect-suppression:thm:independence}
Let $G$ be a cubic counterexample of minimum order. Suppose $A$ is
independent, $a=|A|$, and $|V(G)|=2a+q$ with $q\ge0$. The matrix $M$
of Lemma~\ref{two-defect-suppression:lem:suppression} is injective, and its image contains
no unit vector. In particular $q>0$.

Suppose a class of $r\ge2$ rows has identical columns in a full-rank
$q\times(a+q)$ binary matrix $P$ with $\ker P=\operatorname{im} M$. Then
\begin{equation}\label{two-defect-suppression:eq:class}
 d_2\le 2\left\lfloor\frac{a r}{4(r-1)}\right\rfloor.
\end{equation}
There is such a class if $a+q>2^q-1$, with
$r\ge\lceil(a+q)/(2^q-1)\rceil$.
\end{theorem}

\begin{proof}
A kernel vector gives a smaller cubic counterexample by
Lemma~\ref{two-defect-suppression:lem:suppression}. A unit image gives a graph of order at
most $a$ with exactly one defect. Two copies joined at their defects
by a bridge give a cubic counterexample. Its order is at most $2a$,
which is less than $|V(G)|$ for $q>0$. If $q=0$, the row count for a
unit image gives the stronger upper bound $2\lfloor(2a+1)/3\rfloor<2a$,
as $a\ge3$ in a simple cubic bipartite graph. Therefore a square
$M$ could be neither singular nor invertible.

The columns of $P$ are all nonzero, since $e_b\in\ker P$ precisely when
column $b$ is zero. Choose a base row $i_0$ in the indicated class.
For each row $i$ in the class there is a unique $y_i\in\mathbb F_2^A$
with $My_i=e_i+e_{i_0}$, using $y_{i_0}=0$. The $y_i$ are distinct,
and $M(y_i+y_j)=e_i+e_j$ for $i\ne j$. Their pairwise distances are
even. A coordinate with $w$ ones contributes $w(r-w)$ to the sum
of unordered pair distances, at most $r^2/4$. Some pair has distance
at most $ar/(2(r-1))$. Lemma~\ref{two-defect-suppression:lem:suppression} and the bound on the
number of distinct nonzero columns of $P$ give the result.
\end{proof}

\begin{corollary}\label{two-defect-suppression:cor:three}
If $q=2$ in Theorem~\ref{two-defect-suppression:thm:independence}, each vertex of $A$ has one
neighbour in each of the three column classes of $P$. The graph
arising from the pair step can be taken to have an even spanning
two-factor and a proper edge-colouring with three colours.
\end{corollary}

\begin{proof}
The three columns of $P$ on the neighbours of a vertex in $A$ sum to
zero and are nonzero, so they are the three distinct nonzero vectors
of $\mathbb F_2^2$. Colour each suppressed edge by its row's class.
The two odd rows are in the same class, and their discarded incidences
are at distinct vertices: each vertex in $A$ has just one incidence
in that class. Every vertex of the suppressed graph has one edge of
each of the two other colours. Those two matchings form the asserted
two-factor. The remaining edges, in the third colour, are another
matching.
\end{proof}

\begin{corollary}\label{two-defect-suppression:cor:independence-bound}
If $d_2\ge t\ge4$, a minimum-order cubic counterexample of order
$n\le4t-6$ has independence number at most $n/2-2$.
\end{corollary}

\begin{proof}
An independent set of size $n/2$ would have $q=0$ in
Theorem~\ref{two-defect-suppression:thm:independence}. For an independent set of size
$a=n/2-1$, take $q=2$ and $r\ge(a+2)/3$. Then the even support in
\eqref{two-defect-suppression:eq:class} has size at most
\[
 \frac{ar}{2(r-1)}\le \frac{a(a+2)}{2(a-1)}
 = \frac{a+3+3/(a-1)}{2} < t
\]
when $3\le a\le2t-4$. The last expression is increasing for
$a\ge3$ and is below $t$ at $a=2t-4$. In the case $a=2$, cubic
$G$ has order six and contains a four-cycle: it is the complement
of a six-cycle or of two triangles. No cubic counterexample has
smaller order. This contradicts $d_2\ge t$.
\end{proof}

\begin{lemma}\label{two-defect-suppression:lem:finite}
If every power-free subcubic graph of minimum degree two with at most
one defect has order above $N$, then to show $d_2>N$ it suffices to
exclude biconnected power-free graphs of even order at most $N$ with
exactly two defects.
\end{lemma}

\begin{proof}
A minimum-order example with at most two defects is connected, because
one could otherwise take a component. In a connected subcubic graph,
a cut vertex must have an incident bridge. Choose a side of that
bridge containing at most one original defect. If the endpoint in this
side was cubic, the side has minimum degree at least two and at most two
defects. If the endpoint was a defect, it now has degree one and its
neighbour in the side was cubic. Deleting the degree-one vertex leaves
the neighbour as the unique defect. Both cases give a smaller graph.
Thus a minimum-order example is biconnected, and if its order is at
most $N$, has exactly two defects by hypothesis. The degree sum forces
even order.
\end{proof}

\begin{corollary}\label{two-defect-suppression:cor:edgecuts}
Let $G$ be a connected, bridgeless, power-free cubic graph of order $n$.
If $r\ge2$ distinct edges are such that deleting any two disconnects
$G$, then $r d_2\le n$.
\end{corollary}

\begin{proof}
Delete the $r$ edges and contract each remaining component to a vertex.
The resulting multigraph is connected and has no loops: the ends of
each deleted edge are separated by one of the two-edge cuts. Every
cycle in the multigraph can be lifted to a simple cycle in $G$, by
choosing a path inside each component between the pertinent ends of
its two incident edges. A path may have length zero if the ends
coincide. Any cycle using one of the deleted edges must use all $r$ of
them, since every pair is an edge cut. A cycle exists in the multigraph,
as the image of a simple cycle through any deleted edge is a nonempty
closed trail. Hence the multigraph consists of a single cycle, which
can be a pair of parallel edges when $r=2$.

Each of its components in $G$ attaches to the rest by two edges. These
edges attach to distinct vertices in the component: if they met at a
single vertex, its third edge, internal to the component, would be a
bridge of $G$. Each component therefore has two defects, and has at
least $d_2$ vertices. Their orders sum to $n$.
\end{proof}

\subsection*{Finite verification}

An exact generation with \texttt{geng} from nauty 2.9.3 excludes every
biconnected power-free graph of order at most 24 with exactly two
degree-two vertices and all other vertices cubic. The inputs are even
$v=4,6,\ldots,24$, minimum degree two, maximum degree three, and
exactly $3v/2-1$ edges. These degree and edge constraints impose the
required degrees. The native four-cycle filter and an exact
simple-path search through the newest vertex reject the three
relevant cycle lengths $4,8,16$. Any newly created cycle uses that
vertex, so the test is sound at every step of vertex augmentation.
On orders through 12 the sets from the four- and eight-cycle filters
were compared graph-for-graph to unpruned generation filtered by a
separate Python cycle search. Source, the completion lines, and
reproduction instructions are in \texttt{verification/two-defects/}.

\begin{corollary}\label{two-defect-suppression:cor:finite-bounds}
Using Ducoffe and Dumitru's cubic exclusion through order 48, every
power-free cubic bipartite graph has at least 100 vertices, and a
minimum-order cubic counterexample on at most 94 vertices has
independence number at most $n/2-2$. With Olsen's reported one-defect
exclusion through order 32, the corresponding bounds are 108 and 98.
\end{corollary}

\begin{proof}
Ducoffe and Dumitru~\cite{two-defect-suppression:dd} give $d_0\ge50$. A graph with one
defect on at most 24 vertices could be joined to a copy by a bridge
at the defects, giving a cubic counterexample on at most 48 vertices.
Thus $d_1\ge25$, and the enumeration and Lemma~\ref{two-defect-suppression:lem:finite}
give $d_2\ge25$. The singular case requires at least 150 vertices,
and Corollary~\ref{two-defect-suppression:cor:bipartite-four} yields 100 in the invertible
case. Corollary~\ref{two-defect-suppression:cor:independence-bound} gives the independence bound.

With Olsen's exclusion~\cite{two-defect-suppression:olsen}, $d_1\ge33$. A minimum-order
graph with at most two defects below order 26 would then be
biconnected with exactly two defects, hence of even order and excluded
by the enumeration. This gives $d_2\ge26$, and an invertible
bipartite graph has at least 104 vertices. If each part has $m=52$
or $53$ vertices, use $D=33$ in \eqref{two-defect-suppression:eq:plotkin}. The right-hand side
is at most $2\lfloor 33\cdot20/52\rfloor=24$, a contradiction.
Thus there are at least 108 vertices. The independence bound uses
$t=26$ in Corollary~\ref{two-defect-suppression:cor:independence-bound}.
\end{proof}

\section{Inverse codes for cubic bipartite graphs}

Call a graph \emph{power-free} if it contains no simple cycle whose
length is a power of two. All graphs here are finite and simple.

\begin{lemma}\label{binary-suppression:lem:binary}
Let $G=(A,B;E)$ be a bipartite graph without a four-cycle. Assume
$|A|>0$, every vertex in $A$ has degree at least three, and every vertex
in $B$ has degree at most three. Let $M\in\mathbb F_2^{B\times A}$ be
its biadjacency matrix. If $x\ne0$ and $Mx$ has weight at most one, then
$G$ contains the subdivision of a nonempty simple graph $K$ obtained
by replacing every edge by a two-edge path. The vertices of $K$ are
the support $S$ of $x$. All vertices have degree at least three, with
at most one exception of degree two. If $Mx=0$ there is no exception.
Moreover, writing $b=|B|$,
\[
  3|S|\le
  \begin{cases}
  2b & \text{if }Mx=0,\\
  2b+1 & \text{if }Mx\ne0.
  \end{cases}
\]
In the second case the inequality strengthens to $3|S|\le 2b-1$
when the exceptional row has exactly one neighbour in $S$.
\end{lemma}
\begin{proof}
Each row of parity zero has either zero or two neighbours in $S$.
If there is one odd row, drop one of its incident edges to $S$.
It now also has zero or two such neighbours. The deleted edge costs
just one unit of degree, at its end in $S$. Suppress every vertex in
$B$ with two neighbours in the remaining graph on $S\cup B$ and
discard isolated vertices of $B$. There are no loops, and two
parallel edges would give a four-cycle in $G$. Distinct edges of $K$
have distinct suppressible vertices. Before the deletion, the degree
sum from $S$ into $B$ is at least $3|S|$. Each even row contributes at
most two and the odd row, if present, contributes one or three.
\end{proof}

If $G$ is power-free, then $K$ is power-free, since its simple cycles
lift to simple cycles of twice the length. A graph $K$ with a single
degree-two vertex gives a power-free graph of minimum degree three
on $2|V(K)|-1$ vertices by identifying that vertex in two disjoint
copies. If all other vertices of $K$ have degree exactly three, joining
the two copies by a bridge between the degree-two vertices gives a
power-free cubic graph on $2|V(K)|$ vertices. A simple cycle in either
construction stays in one copy.

\begin{theorem}\label{binary-suppression:thm:cubic}
Suppose an $n$-vertex cubic bipartite graph is power-free. There exists
a power-free cubic graph on at most $2\lfloor(n+1)/3\rfloor<n$ vertices.
If its binary biadjacency matrix is singular, there exists one on at
most $\lfloor n/3\rfloor$ vertices.
\end{theorem}
\begin{proof}
The two parts have size $n/2$. If $M$ is singular, choose a nonzero
kernel vector. Otherwise choose the unique solution of $Mx=e_j$ for
any unit vector $e_j$. Apply Lemma~\ref{binary-suppression:lem:binary}. All the vertices
of $K$ remain cubic except the one degree-two vertex in the unit
syndrome case. In that case join two copies by a bridge as above.
In particular, if $g_3$ is a lower bound for the order of a cubic
counterexample, every power-free cubic bipartite graph has an even
order $n$ satisfying
\[
n\ge \frac{3g_3}{2}-1,
\qquad
n\ge 3g_3\quad\text{when $M$ is singular}.
\]
\end{proof}

\begin{theorem}\label{binary-suppression:thm:global}
A counterexample of minimum order among all simple graphs cannot
contain a bipartite subgraph $G'=(A,B;E')$ as in Lemma~\ref{binary-suppression:lem:binary}
whose matrix has a nonzero kernel or has a unit vector in its image.
In particular this excludes such a subgraph if $|B|=|A|$, or if
$|B|=|A|+1$ and some vertex of $A$ has odd degree in $G'$.
\end{theorem}
\begin{proof}
The kernel or image condition gives $K$ by the lemma. If necessary,
glue two copies at its unique degree-two vertex. Counting edges of
$G'$ gives $3|A|\le|E'|\le3|B|$, so the new graph has order at most
$2|A|-1<|A|+|B|$. It is a smaller counterexample.

For the last assertion assume $M$ has full column rank. The image is
all of $\mathbb F_2^B$ in the square case. In the other case it is a
hyperplane. If a hyperplane contains no unit vectors, its nonzero
defining functional has all coordinates equal to one. Its elements
would all have even weight, whereas the column for the specified
vertex has odd weight.
\end{proof}

\subsection*{Bipartite sides of small cuts}

The kernel-or-unit argument in Theorem~\ref{binary-suppression:thm:global} also applies
when one part of a subcubic bipartite graph has no degree loss or
when it has just one vertex of degree two. In the latter case drop
that vertex from the branch candidates and retain the other part
as rows. All remaining branch candidates still have three incident
edges. Whenever there are at least as many candidates as rows minus
one, either comparison produces a cubic graph by joining two
copies at the deficient vertex if one occurs.

\begin{corollary}\label{binary-suppression:cor:shores}
Suppose $G$ minimizes the order of a cubic counterexample. There
is no nontrivial bipartite connected induced subgraph $F$ with
at most three edges of $G$ between $V(F)$ and its complement.
Here nontrivial means $|V(F)|\ge2$.
\end{corollary}
\begin{proof}
For the parts $A,B$ of $F$, let $q_A,q_B$ count the edges leaving
through their respective vertices. The degree sum identity is
$3(|A|-|B|)=q_A-q_B$. When $q_A+q_B\le3$, the possible cases up
to reflection are $(0,0),(1,1),(0,3)$. In the first case the two
parts are cubic and balanced. In the second case each part has
one degree-two vertex. Take the cubic vertices on one part as
branch candidates, leaving one more row than column. In the last
case the smaller part has only cubic vertices, and the larger
part has one extra vertex. The possible degree-one vertices on
the row side cause no problem in Lemma~\ref{binary-suppression:lem:binary}.

In all three cases our construction, with a bridge if necessary,
gives a cubic counterexample on at most $2\lfloor(2b+1)/3\rfloor$
vertices, where $b$ is the size of the row side. Since the branch
candidates have degree three in $F$, there are at least three
rows. For $b\ge3$ one has $\lfloor(2b+1)/3\rfloor\le b-1$ and
the shore has at least $2b-1$ vertices. The new graph is strictly
smaller than $F$ and hence than $G$.
\end{proof}

In a cubic bipartite graph one may also apply the construction
after excluding any chosen vertex from the branch candidates.
The rows still number only one more than the candidates. If the
graph after deleting that vertex has no power-of-two cycle, its
suppressed graph has at most $\lfloor(n+1)/3\rfloor$ vertices and
has minimum degree three or a single degree-two exception.
Thus the exclusion through order 32 allowing one exception
in~\cite{binary-suppression:olsen} implies that every cubic bipartite graph on at
most 96 vertices has a power-of-two cycle avoiding any one
prescribed vertex.

\begin{theorem}\label{binary-suppression:thm:localcodes}
Let $G=(A,B;E)$ be as in Lemma~\ref{binary-suppression:lem:binary} and assume that $G$
contains no power-of-two cycle. For each $a\in A$ choose a binary
linear space $C_a$ on its incident edges such that every nonzero
vector has weight at least three. If $\sum_{a\in A}\dim C_a\ge |B|$,
then there is a smaller graph of minimum degree three without a
power-of-two cycle. In particular, a minimum-order counterexample
cannot contain such a bipartite subgraph.
\end{theorem}
\begin{proof}
Send the direct sum of the $C_a$ to $\mathbb F_2^B$ by adding the
selected edge indicators at each $b$. If the map has a nonzero kernel,
use any nonzero kernel vector. Otherwise dimensions imply it is a
linear isomorphism, and a unit vector has a nonzero preimage.
Retain the edges indicated by the preimage. At each used vertex in
$A$ there are at least three edges. Every row has zero or two selected
edges except possibly one, where we drop one edge. Suppress and,
if needed, identify the degree-two vertices of two copies as in
Lemma~\ref{binary-suppression:lem:binary} and Theorem~\ref{binary-suppression:thm:global}. The resulting
graph has at most $2|A|-1<|A|+|B|$ vertices.
\end{proof}

For a vertex of degree $d$, take direct sums on blocks of incident
edges. A block of size three contributes one dimension by repetition.
A block of size five contributes two, using generators $11100$ and
$00111$. A block of size seven contributes four, using the kernel
of a $3\times7$ matrix whose columns are the distinct nonzero binary
triples. A block of size four contributes one by repetition.
For $d\ne4$ and $d\ge3$ a decomposition into blocks of sizes
three, five and seven always exists. Each has dimension at least
one third of its size. If every vertex in $B$ has degree three,
then $|B|=\sum_{a\in A}d(a)/3$. Consequently a bipartite graph whose
one part is cubic and whose other part has no vertex of degree four
is excluded from the unrestricted minimum-order case. The same
holds if the surplus from the five- and seven-edge blocks covers
the deficit of the four-edge blocks.

\subsection*{The boundary of the order estimate}

Let $m=|A|=|B|$ in the cubic case and suppose $M$ is invertible over
$\mathbb F_2$. For each $j\in B$ put $x_j=M^{-1}e_j$,
$S_j=\operatorname{supp}(x_j)$, and
$Z_j^0=\{b\in B: N(b)\cap S_j=\varnothing\}$.

\begin{lemma}\label{binary-suppression:lem:equalzeros}
Assume $G$ has no power-of-two cycle. If $i\ne j$ and $Z_i^0=Z_j^0$,
there exists a nonempty graph on at most $|S_i\mathbin{\triangle}S_j|$
vertices without a power-of-two cycle, with minimum degree at least
three or with precisely one vertex of degree two and all others
of degree three.
\end{lemma}
\begin{proof}
Use $D_1=S_i\setminus S_j$ and $D_2=S_j\setminus S_i$ as branch
vertices. For $b\notin\{i,j\}$ both sets $S_i,S_j$ have either no
neighbours or two neighbours, and in the two-neighbour case the
two pairs must intersect. The row supplies zero or two neighbours
in $D_1\cup D_2$, with one from each side in the latter case.
At each of $i,j$ there are one or three neighbours in the symmetric
difference. In the three-neighbour case the two colours occur,
since the even set at that row has two neighbours and the odd
set has one. Drop one edge in each odd row so that the remaining
rows are empty or meet both colours once. Then suppress as in
Lemma~\ref{binary-suppression:lem:binary}. The resulting graph $D$ is bipartite, cubic
apart from two degree losses, and every cycle lifts to twice its
length in $G$.

If both losses affect a single vertex, delete that vertex of degree
one. Its former neighbour is the only vertex of degree two. If there
are two degree-two vertices in different components, take one
component with an exception. It remains to handle two such vertices
$u,v$ in the same component. If they lie in the same part, add $uv$.
New cycles close even-length paths with one edge and hence have odd
length. If they lie in opposite parts they have disjoint
neighbourhoods. Identify them when nonadjacent and contract $uv$ when
adjacent. In either case new cycles come from odd-length $u$--$v$
paths and keep those odd lengths. The merged vertex has degree four
in the identification case and degree two in the contraction case.
\end{proof}

If
$3|\operatorname{supp}(x_j)|=2m+1$ for every $j$, the count in
Lemma~\ref{binary-suppression:lem:binary} is an equality row by row. In particular the
selected set has three neighbours at row $j$ and two at every other
row. The complement $U_j=A\setminus\operatorname{supp}(x_j)$ therefore
has no neighbour at $j$ and exactly one at each other row. Here the
matrix $Z$ of column indicators of $U_j$ satisfies $MZ=J-I$ over
the integers, a negative Lehman pair~\cite{binary-suppression:lehman}. Each column has
size $s=(m-1)/3$. Each row of $Z$ has size $s$ as well, since
$MZ\boldsymbol{1}=(m-1)\boldsymbol{1}$, $M\boldsymbol{1}=3\boldsymbol{1}$,
and $M$ is invertible over the reals by $MZ=J-I$.

\begin{lemma}\label{binary-suppression:lem:two}
Assume $G$ is power-free and the complement sets above attain
equality for every $j$. There exists a nonempty power-free graph on
at most $2\lfloor(2m+1)/9\rfloor$ vertices that either has minimum
degree three or has precisely one vertex of degree two and all
others of degree three.
\end{lemma}
\begin{proof}
The average of $|U_i\mathbin{\triangle}U_j|$ over unordered pairs
is $2s(m-s)/(m-1)=(4m+2)/9$. Choose a pair with size at most the
average, rounded down to an even integer, which is
$2\lfloor(2m+1)/9\rfloor$. Complementation preserves the symmetric
difference and each $Z_j^0$ is empty. Apply Lemma~\ref{binary-suppression:lem:equalzeros}.
\end{proof}

\begin{corollary}\label{binary-suppression:cor:bound}
The cubic and general exclusions through orders 48 and 40 reported by
Ducoffe and Dumitru imply that a cubic bipartite counterexample has
at least 76 vertices, or at least 150 if its biadjacency matrix is
singular over $\mathbb F_2$. Using instead the cubic lower bound of
54 attributed to Markstr\"om by Exoo~\cite{binary-suppression:exoo} gives thresholds
82 and 162 respectively, still using the general exclusion.
Combining the Ducoffe--Dumitru exclusions with the computational
exclusion through order 32 allowing one degree-two vertex reported
in~\cite{binary-suppression:olsen} gives a lower bound of 100 vertices.
\end{corollary}
\begin{proof}
Theorem~\ref{binary-suppression:thm:cubic} first gives $n\ge74$, and $n\ge150$ in the
singular case. At $n=74$ every inverse column must have weight at
least 25 by the cubic exclusion, and at most 25 by the row count.
Hence equality holds and Lemma~\ref{binary-suppression:lem:two} gives a graph on at
most 16 vertices. If it has minimum degree three this contradicts
the general exclusion. Otherwise joining two copies by a bridge
contradicts the cubic exclusion. If the cubic lower bound is 54,
the first candidate order becomes 80. Every inverse column would
then have weight 27, and the same equality argument gives a graph
on at most 18 vertices.

The second search forces every kernel support, or unit preimage
support, to have at least 33 vertices. In the invertible case this
first gives $n\ge98$. If $n=98$, every unit preimage attains the
upper bound 33 and Lemma~\ref{binary-suppression:lem:two} gives a graph on at most
22 vertices, again contradicting the reported exclusions. All
orders of cubic bipartite graphs are even.
\end{proof}

\begin{corollary}
Assume the exclusions used for the bound 100 in
Corollary~\ref{binary-suppression:cor:bound}. A cubic bipartite counterexample on 100
vertices would admit a colour-preserving automorphism fixing at most
one vertex of each colour.
\end{corollary}
\begin{proof}
The earlier bounds force $M$ to be invertible. Every $S_j$ has odd
size, since each column of $M$ has odd weight and $Mx_j$ has odd
weight. Each $S_j$ has at least 33 elements by the one-exception
exclusion and at most $\lfloor101/3\rfloor=33$ by the row count.
The same argument for $M^T$ shows that the binary inverse has all
row and column sums 33 over the integers.

Call $j$ of the first type if it sees one neighbour in $S_j$.
Such a column has no empty row, by counting incidences. The other
type sees three neighbours at $j$ and has precisely one empty row
$p(j)$. Put $p(j)=j$ for the first type. If there are two columns
of the first type, apply the construction of Lemma~\ref{binary-suppression:lem:equalzeros}.
The branch set has at most 34 vertices since both complements have
size 17. The defects are on opposite sides. A separate component
with a single defect has at most 32 vertices, as the other component
needs at least three. The adjacent-defect contraction also has
at most 32 vertices when the branch set has size at most 32.

In the remaining case of size 34 the complements are disjoint.
Each exceptional row has all three of its neighbours in the branch
set, two of one colour and one of the other. Choose which of the
two same-colour incidences to drop at each row. The edges generated
by these two rows never join the two chosen defects. If all four
choices gave adjacent defects, the edges from the other rows would
contain a four-cycle, giving an eight-cycle in $G$. Thus the defects
can be chosen nonadjacent. Merging them when in the same component
gives minimum degree three on at most 33 vertices. In all cases
two columns of the first type contradict an exclusion.

Let $Z$ now be the integer matrix of complement indicators. Then
$MZ=J-I+2P$, where column $j$ of $P$ has a one only at $p(j)$.
Since $Z$ has row and column sums 17, comparing row sums in this
identity gives $P\boldsymbol{1}=\boldsymbol{1}$. Thus $P$ is a
permutation matrix. Applying the same calculation on the other
part gives $ZM=J-I+2Q$ for a permutation matrix $Q$. Associativity
and $JM=MJ$ give $PM=MQ$, which says $PMQ^{-1}=M$. The fixed
points of $P$ are precisely the columns of the first type. The
traces of $MZ$ and $ZM$ are equal, so $P$ and $Q$ have equally
many fixed points. This gives the stated automorphism.
\end{proof}

\subsection*{Using the adjacency matrix of a nonbipartite graph}

For a cubic graph, the direct analogue would select an independent
branch set from a nonzero kernel vector or a unit preimage of its
full binary adjacency matrix. Independence allows the vertices
outside the branch set to serve as distinct internal vertices of
the length-two paths. All four of Markstr\"om's 24-vertex cubic
graphs without 4- or 8-cycles lack such a support. Their binary
ranks in the graph6 table order are $20,24,22,24$.
The script \texttt{check\_binary\_examples.py} enumerates each
feasible affine solution space and tests independence. It also
reconstructs 8-cycles by both suppression cases on the 14- and
16-vertex cyclic Haar graphs with offsets $0,1,3$.
The four Markstr\"om graphs contain 16-cycles. The calculation
excludes an adjacency-matrix extension based only on forbidding
4- and 8-cycles. The graph6 inputs are from~\cite{binary-suppression:austegard}.

The same script checks that the second graph in the table has no
uniform four-edge subdivision of $K_4$. It enumerates branch
quadruples and checks all six required paths for disjoint interiors.
In a cubic graph a uniform two-edge subdivision with at most one
degree-two branch would supply an independent support of the tested
kind. At most one branch has an unused ambient edge, and an unused
edge between two branches would require two such incidences. For a
uniform four-edge subdivision, the absence of 4- and 8-cycles also
excludes a loop or parallel edges in the kernel. A simple kernel
on more than four vertices with at most one exception needs at
least 26 vertices after the subdivision. The only four-vertex
kernel is $K_4$. Lengths of eight or more for the individual paths
already require at least 46 vertices. Thus this example also
excludes a universal dyadic subdivision reduction based only on
the 4- and 8-cycle restrictions.

Ducoffe and Dumitru give the uniform two-edge subdivision
reduction~\cite[Lemma~3.5 and Theorem~3.8]{binary-suppression:dd} and report the cubic
exclusion used in Corollary~\ref{binary-suppression:cor:bound}.
Their one-exception equivalence~\cite[Theorem~4.2]{binary-suppression:dd} is the
identification operation used here. The search allowing one
degree-two vertex is documented in~\cite{binary-suppression:olsen}.

\section{Integer nonbacktracking bounds}

Let $G$ be a finite simple cubic graph on $n$ vertices. Write $A$ for
its adjacency matrix and $B$ for its nonbacktracking matrix on directed
edges. The trace $\operatorname{tr}B^j$ counts cyclically nonbacktracking
closed walks of length $j$. In the bipartite case write $m=n/2$; in
the general case write $m=n$. The starting point is the spectral bound
of Olsen for $\operatorname{tr} B^L=0$~\cite{nonbacktracking-bounds:olsen}. The integrality of
the entries of an adjacency polynomial strengthens it.

\begin{theorem}\label{nonbacktracking-bounds:thm:trace}
Let $k\ge2$ be even. If $\operatorname{tr} B^{2k}=0$, then
\[
 m\ \ge\ 2^{k-1}+5.
\]
In particular, for a missing nonbacktracking walk length $16$, the
order of a cubic graph is at least $134$, or $266$ if bipartite.
\end{theorem}

\begin{proof}
Let $p_j(t)=\mu_+(t)^j+\mu_-(t)^j$ where $\mu_\pm(t)$ are the roots
of $z^2-tz+2$. Equivalently $p_0=2$, $p_1=t$ and
$p_j=tp_{j-1}-2p_{j-2}$, so $P=p_k(A)$ is symmetric and integral.
Put $s=2^k$. The Ihara--Bass determinant identity in the cubic case
gives, for even $j$,
\[
 \operatorname{tr}B^j=n+\operatorname{tr}p_j(A).
\]
The extra $n$ comes from the $n/2$ eigenvalues of $B$ at each of $1$
and $-1$ in the determinant factor $(1-u^2)^{n/2}$. Also
$p_{2k}=p_k^2-2s$ and $p_k(3)=s+1$. A cyclically nonbacktracking
walk of length $k$ could be traversed twice, so its trace is zero as
well. Consequently
\[
 \operatorname{tr}P=-n,\qquad
 \sum_{x,y}P_{xy}^2=n(2s-1),\qquad
 P\boldsymbol{1}=(s+1)\boldsymbol{1}.
\]
When $G$ is bipartite, $P$ has support within the two parts because
$p_k$ is an even polynomial. Count all $nm$ entries within the parts
in that case, or all $nm=n^2$ entries otherwise. For each integer
$z$, put $f(z)=z^2-3z+2=(z-1)(z-2)\ge0$. On the diagonal,
$\sum_x P_{xx}^2\ge n$ by Cauchy--Schwarz and the diagonal sum $-n$.
Thus the diagonal alone contributes at least $6n$ to the sum of $f$.
The total sum of $f$ on the counted entries is
$n(2s-1)-3n(s+1)+2nm=n(2m-s-4)$, proving the bound.
\end{proof}

\begin{corollary}\label{nonbacktracking-bounds:cor:girth}
Suppose $k$ is even, $G$ has girth $g$ with $k<g\le 2k$, and $G$
has no simple cycle of length $2k$. Put $h=g-k-1$ and
\[
 e=1+\!\!\sum_{\substack{2\le j\le h\\j\text{ even}}}\!3\cdot2^{j-1},
 \qquad
 o=\!\!\sum_{\substack{1\le j\le h\\j\text{ odd}}}\!3\cdot2^{j-1}.
\]
Then $n\ge 2^{k-1}+2+3e+o$. If $G$ is bipartite,
$n\ge 2(2^{k-1}+2+3e)$.
\end{corollary}

\begin{proof}
A cyclically nonbacktracking closed walk with a repeated vertex splits
at that vertex into two nonempty closed walks with no internal
backtrack. Each contains a simple cycle and has length at least $g$.
To see the cycle, take a shortest nonempty subwalk between repeated
vertices of either piece. It is neither a loop nor an internal
two-edge backtrack. Therefore $2k<2g$ and the absence of $C_{2k}$
imply $\operatorname{tr}B^{2k}=0$.

Let $W_j$ count nonbacktracking walks of length $j$ with given start
and end vertices, without imposing a condition at the start/end
junction. Then $W_0=I$, $W_1=A$, $W_2=A^2-3I$ and
$W_j=AW_{j-1}-2W_{j-2}$ for $j\ge3$. Substituting the recurrences
gives for positive even $k$
\[
 p_k(A)=W_k-W_{k-2}-W_{k-4}-\cdots-W_0.
\]
Every nonbacktracking walk of length at most $k$ is simple, since the
girth exceeds $k$. If $x,y$ are at distance $j\le h$, their shortest
path is the only path of length at most $k$ between them: any two such
paths, one of length $j$, would have a cycle in their union of length
at most $j+k<g$. This also covers $x=y$ using the walk of length zero.
Thus $P_{xy}=-1$ at the even distances $j\le h$ and $P_{xy}=0$ at
the odd ones. Since $2h+1<g$, every vertex has the stated numbers of
vertices at these distances by the cubic tree count. In the sum of
$f$ from Theorem~\ref{nonbacktracking-bounds:thm:trace}, each such $-1$ contributes $6$ and
each such zero contributes $2$. In the bipartite case the odd distances
are outside the counted entries. This gives both bounds.
\end{proof}

For example, a cubic graph of girth at least $12$ on fewer than $166$
vertices contains a $16$-cycle, and a cubic bipartite graph of girth at
least $12$ on fewer than $302$ vertices contains one. For girths $12$
through $15$ this follows from the bounds with $h\ge3$. Girth $16$
already supplies the required cycle. At girth at least $17$, the
radius-eight cubic tree count gives at least $766$ vertices.

\section{Shortest odd cycles and pentagon components}

Robertson classified connected cubic graphs of girth five whose edges
all lie on pentagons~\cite{pentagon-support:robertson}. We study the components of the
pentagon union when eight-cycles are forbidden, and first give a
cycle-cover argument that applies at any odd girth.

\begin{lemma}\label{pentagon-support:lem:cover}
Suppose a family of simple cycles of a finite cubic graph covers all
its edges. Some two cycles share an edge and take different
continuations at both endpoints of that edge.
\end{lemma}

\begin{proof}
At an endpoint of an edge $e$, call $e$ mixed if cycles in the family
through $e$ use both possible continuations there. If $e$ is mixed at
both endpoints, two cycles differ at both: their pairs of continuation
choices lie in $\{0,1\}^2$, and any subset projecting onto both
coordinates contains an opposite pair.

Assume no edge is mixed at both endpoints. At each vertex the family
uses at least two of the three incident edge pairs. Where it uses
all three, all incident edges are mixed. Where it uses exactly two,
their common edge is the only mixed edge at that vertex. Its cycle
count is the sum of the two other incident edge counts, so is greater
than either of them. Starting at any vertex, follow a mixed edge to
its other end. There it is unmixed, so just two edge pairs are used
and the unique mixed edge has a strictly greater count. Iterating
would give an indefinitely increasing sequence of cycle counts.
\end{proof}

\begin{theorem}\label{pentagon-support:thm:odd}
Suppose a finite cubic graph has odd girth $g$ and every edge lies on
a cycle of length $g$, where $g$ denotes the girth among all cycles.
Then it contains a cycle of length $2g-2$. In particular this proves
the Erd\H{o}s--Gy\'arf\'as conjecture for cubic graphs of girth
$2^k+1$ whose shortest cycles cover their edges.
\end{theorem}

\begin{proof}
Between any two vertices on a girth cycle of odd length $g$, the
shorter arc is the unique shortest path. A different path of no
greater length would give a cycle of length at most $g-1$ in the
union. Thus the intersection of two distinct girth cycles is
connected whenever nonempty, and is a path. Its length is at most
$(g-1)/2$, since a longer shared path would force the complementary
shorter arc to be shared too. Apply Lemma~\ref{pentagon-support:lem:cover} to the
girth cycles. The two cycles it gives share just the edge with
different continuations. Their symmetric difference is the desired
cycle.
\end{proof}

\begin{theorem}\label{pentagon-support:thm:pentagons}
Suppose a finite simple cubic graph is triangle-free and contains
neither $C_4$ nor $C_8$. In the subgraph formed by the union of its
pentagons, each connected component consists of one of the following.
\begin{enumerate}
\item A single pentagon.
\item Two pentagons with a common path of length two, forming a theta
      with path lengths $2,3,3$.
\item Three pentagons on seven vertices. The union is a triangle and
      three internally disjoint two-edge paths from its vertices to
      a common centre.
\end{enumerate}
Each component is induced. At least $3|V(G)|/14$ edges of $G$ lie on
no pentagon.
\end{theorem}

\begin{proof}
If there are pentagons then the girth is five. By the geodesic
argument in Theorem~\ref{pentagon-support:thm:odd}, any two intersect in a path of
length at most two. It contains an edge by cubicity, and its length
cannot be one, since that would give an eight-cycle. If an edge is in
more than one pentagon, at one endpoint all the pentagons through it
must use the same continuation, by the continuation-pair argument in
Lemma~\ref{pentagon-support:lem:cover}. Otherwise two of them would share just that
edge. A fixed two-edge path is on at most two pentagons: extend it by
one edge at an end in at most two ways, and the last vertex must then
be a common neighbour of the two end vertices. There is at most one
such neighbour because $G$ is $C_4$-free. Hence an edge is on at most
two pentagons.

In the intersection graph of pentagons, a vertex has at most two
neighbours, because each neighbour uses two edges of that pentagon
and the overlaps are edge-disjoint. If a pentagon intersects two
others, the two overlap paths meet at a vertex of that pentagon.
The other two pentagons therefore intersect as well. This makes the
intersection graph a disjoint union of cliques of order at most
three. In a component of three pentagons, let $v$ be the common
vertex just found. Each pair shares a two-edge path starting at
$v$, and the three paths take the three distinct incident edges.
They have no further common vertices, since that would form a
triangle or a four-cycle. Each pentagon uses two of the paths and
joins their outer ends by one edge. This is the third listed shape.

Any additional edge inside a component would join two of its
degree-two vertices. In the first shape a chord of the pentagon
gives a triangle. In the second shape every nonadjacent pair of
degree-two vertices is at distance two or three, and in the third
shape all degree-two vertices have the common neighbour $v$. An
additional interior edge in any shape gives a triangle or a
four-cycle.

The three shapes have orders $5,7,7$ and respectively $5,5,3$
incidences with edges outside the pentagon union. Vertices off the
union have three such incidences each. The total number of those
incidences is at least $3|V(G)|/7$, and each edge counts twice.
\end{proof}

\begin{corollary}
The Erd\H{o}s--Gy\'arf\'as conjecture holds for every cubic graph built
by joining copies of the seven-vertex three-pentagon shape at their
three degree-two vertices, one new edge at each such vertex, between
distinct copies.
\end{corollary}

\begin{proof}
Write $p_i$ for the degree-two vertices and $x_i$ for their neighbours
on the outer triangle. Between $p_1$ and $p_2$ there are paths of
every length $2$ through $6$. Use the centre for length two, one or
two edges of the triangle for lengths three and four, and the centre,
$p_3$ and one or two edges of the triangle for lengths five and six.
By symmetry the same holds for each pair of ports. Contracting the
shapes gives a loopless cubic multigraph. A cycle of length $r\ge2$
in it, allowing a pair of parallel edges as a two-cycle, lifts to
cycles of every length from $3r$ to $7r$. This interval contains a
power of two.
\end{proof}

\begin{corollary}
If a triangle-free vertex-transitive cubic graph of girth five avoids
$C_4$ and $C_8$, its pentagons form a spanning two-factor.
\end{corollary}

\begin{proof}
Vertex transitivity makes the number of pentagons per vertex constant
and positive. In the theta shape that number is one or two. In the
three-pentagon shape it is two away from the centre and three at the
centre. Thus only the single-pentagon components can occur.
\end{proof}

\subsection*{Pentagon truncation}

Let $Q$ be any finite simple $5$-regular graph with a rotation system.
Its truncation replaces each vertex by a pentagon with its five
incident edges attached in their cyclic order. Suppose two distinct
faces have simple boundaries and meet precisely in their shared edge
and its ends. This holds, for example, if $Q$ has a polyhedral embedding
in any surface and the rotation system is taken from that embedding.
The symmetric difference is a simple cycle of length $r\ge4$. It
uses adjacent ports in each pentagon apart from the ends of the shared
edge. At each of those ends it uses the ports on either side of the
shared edge, at distance two on the pentagon. Lifting this cycle, the
ordinary turns add $1$ or $4$ internal edges and the two exceptional
turns add $2$ or $3$ each. The new graph therefore contains a cycle of
every length in $[2r+2,5r-2]$. This interval contains $16$ if $r$ is
four or five, and it contains a power of two for every $r\ge6$ by
its endpoint ratio. Thus these truncations satisfy the conjecture.

\section{Two-terminal constructions around a ring}

Let $H$ be a connected finite simple graph with two distinct degree-two
vertices $x,y$, and all other degrees at least three. Suppose $H$ has no
simple cycle of length $2^k$ for $k\ge2$. Let $S$ be the set of lengths
of its simple $x$--$y$ paths. A recent path-length reformulation
observes that one can make a counterexample by joining copies of $H$
in a ring when $\max S\le2\min S$~\cite{two-terminal-rings:pathreformulation}. Here we
allow two kinds of joining and give an effective decision for this
construction for every finite $S$.

Take $r\ge3$ disjoint copies. At each interface between $y_i$ and
$x_{i+1}$, either add an edge or identify the two vertices. Do this at
all $r$ interfaces, with subscripts taken modulo $r$. Write $u$ for
the number of added edges. Every unmerged terminal has degree three,
and every merged terminal has degree four. The graph is simple, since
different copies share at most one vertex and each terminal takes part
in only one interface. A simple cycle using multiple copies uses each
interface at most once. Its route around the ring must then use all
interfaces and one terminal path in every copy. Conversely every such
selection gives a simple cycle. Outside the copies, the exact set of
cycle lengths is
\begin{equation}\label{two-terminal-rings:eq:ring}
 rS+u=\{s_1+\cdots+s_r+u:s_i\in S\}.
\end{equation}
Thus this construction gives a counterexample precisely when
$rS+u$ avoids the powers of two. All those lengths are at least three,
so treating $1$ and $2$ as powers makes no difference.

\begin{lemma}\label{two-terminal-rings:lem:fringes}
Let $a=\min S$, $b=\max S$ and $\Delta=b-a$. Assume
$\gcd\{s-a:s\in S\}=1$. Write $U=S-a$ and $V=b-S$, and let
$F_-$ and $F_+$ be the nonnegative integers missing from the additive
semigroups generated by $U$ and $V$, respectively. Then $F_-$ and
$F_+$ are finite, and for all sufficiently large $r$,
\[
 rS=[ra,rb]\cap\mathbb Z\ \setminus\bigl((ra+F_-)\cup(rb-F_+)\bigr).
\]
There are computable nonnegative integers $C,D$ such that even before
this equality holds, $rS$ contains $[ra+C,rb-D]\cap\mathbb Z$ for
every $r$.
\end{lemma}

\begin{proof}
For each residue $i$ modulo $\Delta$, choose a sum $s_i$ of $t_i$
elements of $U$ in that residue. These sums exist since the residues
of $U$ generate the finite cyclic group, so their nonnegative sums
also generate it. When $r\ge t_i$, the values
$s_i+k\Delta$, $0\le k\le r-t_i$, lie in $rU$ by adjoining copies of
$\Delta$ and padding with zeros. In all cases the values of residue
$i$ in $[C,r\Delta-D]$, where
\[
 C=\max_i s_i,\qquad D=\max_i(t_i\Delta-s_i),
\]
lie in that progression. In particular, there are no semigroup gaps
at or beyond $C$ on the lower side, or at or beyond $D$ on the upper
side, by choosing $r$ large and reflecting $rU$ into $rV$ for the latter.
This proves finiteness and the central interval. For each
representable value below $C$ or $D$, choose one finite representation
in the relevant semigroup. Once $r$ exceeds the lengths of all these
representations, padding with zeros gives exactly the asserted fringes.
\end{proof}

Call a residue modulo an integer \emph{recurrent} if it is the residue
of $2^k$ for infinitely many $k$. They can be listed by iterating the
doubling map modulo that integer until a residue repeats.

\begin{theorem}\label{two-terminal-rings:thm:ring}
Write $a=\min S$, $b=\max S$, and put $g=\gcd\{s-a:s\in S\}$, taking
$g=0$ when $S$ is a singleton.
\begin{enumerate}
\item If $g\ne1$ or $b\le2a$, there are arbitrarily large rings that
      avoid powers of two.
\item If $g=1$ and $b>2a+1$, every sufficiently large ring contains
      a power of two, for every choice of its interfaces. In fact
      this holds for every $r$ satisfying $r(b-2a-1)\ge2C+D$,
      with $C,D$ from Lemma~\ref{two-terminal-rings:lem:fringes}.
\item If $g=1$ and $b=2a+1$, put $A=a+1$ and use the sets $F_-,F_+$
      from Lemma~\ref{two-terminal-rings:lem:fringes}. There are arbitrarily large
      avoiding rings precisely when at least one of the following
      finite tests succeeds, for $0\le s<2C+D$.
      \begin{itemize}
      \item There is $h\in F_-$ such that $h-s$ is recurrent modulo
            $A$ and either $2h>s$ or $s-2h\in F_+$.
      \item There is $h\in F_+$ such that $-s-h$ is recurrent modulo
            $2A$ and either $h>s$ or $(s-h)/2\in F_-$.
      \end{itemize}
\end{enumerate}
When there are only finitely many avoiding rings, a bound for $r$ and
the individual surviving $(r,u)$ can be computed from $S$.
\end{theorem}

\begin{proof}
In the singleton case, choose $u$ so $ra+u$ is odd. For $g>1$ even,
all sums have the parity of $ra+u$, so the same choice works. When
$g>1$ is odd, choose a prime $p$ dividing $g$ and set $u\equiv-ra\pmod p$.
For $r\ge p-1$ such a choice is possible with $0\le u\le r$, and
every sum is divisible by $p$. For $b\le2a$ take $u=r$, and for large
$k$ choose $r$ strictly between $2^k/(a+1)$ and $2^{k+1}/(b+1)$.
The interval of possible lengths then lies strictly between two powers.

For $g=1$ and $b>2a+1$, Lemma~\ref{two-terminal-rings:lem:fringes} places an integer
interval from $ra+u+C$ to $rb+u-D$ inside $rS+u$. Its upper endpoint
is at least twice the lower one when $r(b-2a)-u\ge 2C+D$. This proves
the stated uniform bound.

Suppose $g=1$ and $b=2a+1$. Write $s=r-u$ for the number of
identifications. The possible range is $[L,R]$ where
\[
 L=rA-s,\qquad R=2rA-s=2L+s.
\]
For $s\ge2C+D$, the central interval itself has upper endpoint at
least twice its lower endpoint, so only finitely many $s$ need be
considered. Fix one of them. For all large $r$ the fringe formula
applies. The interval $[L,R]$ contains at least one power. To avoid
all powers in the sumset, every power in the interval must lie in
one of its two sets of holes.

If there is a power $P=L+h$ for $h\in F_-$, the only other power
that might be in the interval is $2P$, since $L$ grows and $s,h$ are
fixed. It is in the interval precisely when $2h\le s$, at distance
$s-2h$ from $R$. Also $r=(P+s-h)/A$ is an integer precisely when
$P\equiv h-s\pmod A$. If instead there is a power $P=R-h$ with
$h\in F_+$, the only other possibility is $P/2$, and it is in the
interval precisely when $h\le s$, at distance $(s-h)/2$ from $L$.
Here $r=(P+s+h)/(2A)$ requires $P\equiv -s-h\pmod{2A}$. For large
$r$, each possible residue in these equations is recurrent. Conversely
each successful test supplies unbounded $P$ in the indicated residue,
and hence unbounded integer $r$ with $u=r-s$ and no power in the sumset.

The choices of the finite residue representatives in
Lemma~\ref{two-terminal-rings:lem:fringes} bound when the fringes stabilize. Taking $L$
larger than twice the sum of the fringe bounds and $s$ ensures that no
third power fits in either test. The finite doubling orbits also
bound the powers in nonrecurrent residues. These bounds, together
with the uniform central interval bound in the second case, give a
finite search for any remaining $(r,u)$.
\end{proof}

\begin{corollary}
Suppose $b=2a+1$ and $a+1$ is odd. If $a+1\notin S$, an arbitrarily
large ring gives a counterexample. The same conclusion holds if
$a+1$ is a power of two and $a+1\notin S$.
\end{corollary}

\begin{proof}
The case $g\ne1$ is already covered. Otherwise $1\in F_-$. If
$A=a+1$ is odd, take $h=1$ and $s=0$, since $1$ is recurrent modulo
$A$. If $A$ is a power of two, take $h=s=1$, since $0$ is recurrent
modulo $A$. Both choices pass the lower-fringe test.
\end{proof}

For example the abstract spectrum $S=\{3,6,7\}$ has no avoiding ring
using only added edges. Its extreme weights $4$ and $8$ already give
cycles of lengths $4r,4r+4,\ldots,8r$, which include a power of two.
Using one identification instead does avoid all powers when $r$ is a
large power of two. The range is then $[4r-1,8r-1]$, and the unique
power $4r$ is one above its lower endpoint, a missing length. This
example is arithmetic and does not assert that an eligible $H$ realizes
that spectrum.

\section{Uniform two-edge subdivisions}

\begin{theorem}\label{subdivision-obstruction:thm}
Fix integers $r\ge0$ and $g\ge3$. There are arbitrarily large simple
cubic graphs of girth greater than $g$ that contain no subgraph
obtained by replacing every edge of a nonempty graph $K$ by a
two-edge path, when $K$ satisfies $2\le d_K(v)\le3$ for all $v$ and
at most $r$ vertices of $K$ have degree two. The graphs can be chosen
with any prescribed lower bound on cyclic edge connectivity.
In fact this holds with probability tending to one for uniformly
random labelled cubic graphs conditioned on girth greater than
$\max(g,2r)$.
There is also an absolute $\eta>0$ such that a uniformly random
labelled cubic graph, with probability tending to one, has no such
subdivision with at most $\eta|V(K)|$ degree-two vertices in $K$.
\end{theorem}

\begin{proof}
Take the cubic pairing model on $n$ vertices, with $n$ even.
Let $s$ be the number of branch vertices of a subdivision and $d\le r$
the number of them with degree two. There are $t=(3s-d)/2$ internal
vertices. A prospective embedding of the unordered vertex sets
and used stubs is described by choosing $s$ branch vertices, the
$d$ exceptions, and $t$ other vertices. At each exception and each
internal vertex choose two of its three stubs. Every used branch
stub must be paired with a used internal stub. The expected number
of these selections is
\[
 E_{s,d}=
 \binom{n}{s}\binom{s}{d}\binom{n-s}{t} 3^{d+t}
 \frac{(2t)!(3n-4t-1)!!}{(3n-1)!!}.
 \tag{1}\label{subdivision-obstruction:eq:count}
\]
Use zero for inadmissible indices and $(-1)!!=1$. Counting all such
selections also allows some multigraph kernels, which is harmless
for the upper bound.

First take $s/n\ge\varepsilon$, with $\varepsilon>0$ fixed. Put
$a=\min(s/n,2/5)$. Stirling's formula in \eqref{subdivision-obstruction:eq:count} gives
$\log E_{s,d}=nF(a)+O_r(\log n)$ uniformly for admissible $s,d$,
where
\[
 F(a)=\frac a2\log a+\frac{3a}{2}\log2
       -\left(1-\frac{5a}{2}\right)\log\left(1-\frac{5a}{2}\right)
       +\frac32(1-2a)\log(1-2a).
\]
Here $0\log0=0$. To see the uniformity at the endpoints, use
$\log k!=k\log k-k+O(\log(n+2))$ for every factorial argument
$k\le3n$ and convert the double factorials by
$(2j-1)!!=(2j)!/(2^j j!)$. Replacing $t$ by $3s/2$ and clipping
$s/n$ at $2/5$ changes each normalized argument by $O_r(1/n)$.
The functions $x\log x$ therefore change the exponent by at most
$O_r(\log n)$. The order-$n\log n$ terms cancel.

We check that $F(a)<0$ for $0<a\le2/5$. With
$u=a/[2(1-2a)]$ one has
\[
 F'(a)=\tfrac12\log(16u(1-u)^5).
\]
The expression inside the logarithm increases to its maximum at
$u=1/6$, then decreases. It is above one at $u=1/5$ and below one
at $u=1/4$. The only interior local maximum of $F$ is therefore
between $a=2/9$ and $a=1/4$. Direct substitution gives
\[
 \exp(18F(2/9))=\frac{5^{15}}{2^8 9^9}<\tfrac12 .
\]
Also $16(1/6)(5/6)^5<2$, so $F'(a)<\tfrac12\log2$. Over the
interval $[2/9,1/4]$ this gives an increment of at most
$\log2/72$. The local maximum is strictly negative. Together
with $F(0)=0$, the sign changes of the derivative give the desired
strict inequality on the whole positive interval. Hence the sum
of \eqref{subdivision-obstruction:eq:count} for $s\ge\varepsilon n$ decays exponentially.

For $s\le\varepsilon n$ choose $\varepsilon\le1/4$. Since
$t\ge s$ and $2t\le3s$, the binomial bounds and the pairing factor
give
\[
 \begin{split}
 \binom{n}{s}&\le(en/s)^s,\\
 \binom{n-s}{t}3^t&\le(3en/s)^t,\\
 \frac{(2t)!(3n-4t-1)!!}{(3n-1)!!}
     &\le \left(\frac{2t}{3n-4t}\right)^{2t}
      \le (2s/n)^{2t}.
 \end{split}
\]
Using $\binom{s}{d}3^d\le6^s$ and $t-s=(s-d)/2$ gives
$E_{s,d}\le C^s(s/n)^{(s-d)/2}$ for an absolute constant $C$.
Choose $\varepsilon$ smaller so that $C\sqrt{\varepsilon}\le1/2$.
For $s\ge(2r+10)\log n$, the latter bound is at most
$n^{r/2}2^{-s}$, whose sum is $o(1)$. For
$r<s<(2r+10)\log n$, rewrite it as
$C^r(C\sqrt{s/n})^{s-r}$ and sum a geometric upper bound, again
giving $o(1)$. Thus with probability tending to one the pairing
has no such subdivision with more than $r$ branch vertices.

The event of being simple with girth greater than
$\max(g,2r)$ has probability bounded away from zero by the joint
short-cycle Poisson limit for the pairing model~\cite[Theorem 2.6]{subdivision-obstruction:wormald}.
Conditional on this event the graphs are uniform. A nonempty
graph $K$ of minimum degree two on $s\le r$ vertices has a cycle
of length at most $r$, which would give a cycle of length at most
$2r$ in the cubic graph. This excludes the remaining sizes.

For the proportional claim let $b=t/n$ and $c=d/n$. With
$a=s/n$, the exponent $n^{-1}\log E_{s,d}$ differs by
$O(\log n/n)$ from
\[
 \begin{split}
 \Phi(a,c)={}&-a\log a-b\log b-(1-a-b)\log(1-a-b)\\
     &+a\mathcal H(c/a)+(c+b)\log3+2b\log(2b)\\
     &+\tfrac12(3-4b)\log(3-4b)-\tfrac32\log3 ,
 \end{split}
\]
where $b=(3a-c)/2$ and $\mathcal H(x)=-x\log x-(1-x)\log(1-x)$.
This follows from the same factorial calculation, now keeping $d$
in the exponent. For $a\ge\varepsilon$ this function is continuous
on the compact feasible region, including zero terms by continuity.
Since $\Phi(a,0)=F(a)<0$, compactness gives an
$\eta\in(0,1/2]$ so that $\Phi$ is bounded away from zero on the
negative side throughout the feasible region with $c\le\eta a$.
Here $\varepsilon$ can be fixed first so that
$C\varepsilon^{1/4}\le1/2$.

For $s\le\varepsilon n$ and $d\le\eta s$ the bound above becomes
$E_{s,d}\le(C(s/n)^{1/4})^s$. Sum this with at most $s+1$ choices
of $d$. Up to $s\le10\log n$ the base is at most
$C(10\log n/n)^{1/4}=o(1)$. Beyond that point and up to
$\varepsilon n$ it is at most $1/2$. Both sums tend to zero.
Conditioning the pairing model on simplicity preserves the
conclusion, since simplicity has probability bounded away from zero.

To require cyclic edge connectivity at least $k$, take
$k>\max(g,2r)$. For fixed $k$ the probability of cyclic edge
connectivity at least $k$ in the simple model has a positive limit
by \cite[Theorem 2.12]{subdivision-obstruction:wormald}. Such cubic graphs on $n>2k$ have
girth at least $k$. In fact the vertex set of a shorter cycle of
length $j$ has at most $j$ edges leaving it, and its complement has
at least $(3(n-j)-j)/2>n-j-1$ edges, so contains a cycle.
The absence of the subdivisions already holds with conditional
probability tending to one in the girth range $>\max(g,2r)$.
\end{proof}

\begin{corollary}
For any fixed length cutoff, forbidding power-of-two cycles up to
that cutoff cannot force a nonzero binary vector of independent
support whose image under the adjacency matrix has weight at
most one in a cubic graph.
\end{corollary}
\begin{proof}
For such a support take all edges incident to it. Every outside
vertex has zero or two selected incidences, except for at most
one vertex with one or three. Drop one incidence at that vertex
and suppress every remaining vertex with two selected incidences.
The result has all degrees three except possibly one degree-two
vertex. Girth greater than four makes the suppressed graph simple.
Apply Theorem~\ref{subdivision-obstruction:thm} with $r=1$ and with girth larger than the
cutoff and four.
\end{proof}

For comparison, the pairing count changes at the next dyadic scale.
For $s$ cubic branch vertices write $m=3s/2$. A subdivision using
paths of length $L$ needs $t=(L-1)m$ internal vertices. After
choosing the two used stubs at each internal vertex, pair the $3s$
branch stubs into $m$ abstract edges, then distribute the $t$ internal
vertices in ordered positions on those edges. Each internal vertex
has two choices of orientation. The resulting expected number of
such selections in the pairing model is
\[
 \binom ns\binom{n-s}{t}3^t
 \frac{(3s-1)!!\,t!\,2^t(3n-3s-2t-1)!!}{(3n-1)!!}.
\]
This counts pairings with a possibly nonsimple kernel. If $a=s/n$
and $b=t/n$, the normalized logarithm tends to
\[
 \frac a2\log a+b\log2 -(1-a-b)\log(1-a-b)
   +\frac{3-3a-2b}{2}\log(1-a-2b/3).
\]
For $L=4$ and $a=1/10$, the exponential of twenty times this limit
is $2^{26}/5^{10}>1$. Thus the first moment used for $L=2$ has
positive exponential rate at $L=4$ for a fixed positive branch
density. Existence at that scale requires a different argument.
\section*{Research disclosure and materials}
The work was developed with AI assistance in MathLab under the direction
of Chengyi Fang. Proofs, source and any computational materials used in
the results are associated with the versioned MathLab release.

\end{document}